\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Aut}{\operatorname{Aut}}
\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\newcommand{\OO}{\mathcal O}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\HH}{\mathcal H}
\title[Hexagons and binary forms]{Lattice hexagons and marked binary quadratic forms}
\begin{abstract}
We give mutually inverse algorithms for the class number
identity in the monograph's enumeration of lattice hexagons. To a
triple we associate the norm on an oriented plane of integral
intertwiners with a fixed primitive triple. In the reverse
direction a Euclidean algorithm on pairs of Eisenstein
integers supplies a frame. The twelve choices of frame
give six, three or two distinct triples according to the
proper symmetries of the binary form. The construction treats
imprimitive forms without separating their contents.
It uses Dickson's representation theorem for existence of
a starting point and requires no embedding counts.
\end{abstract}
\maketitle

\section{Which objects correspond?}
Put
\[
 Q(t,a,b)=3t^2+4(a^2+ab+b^2),\qquad
 r(D)=\#\{(t,a,b)\in\Z^3:Q(t,a,b)=D\}.
\]
Throughout,
\[
 D>0,\qquad D\equiv0,3\pmod4,\qquad 9\nmid D,\qquad
 D\not\equiv2\pmod3 .
\]
Fix a root $\lambda^2=D$ in $\F_3$ and write
\[
 S_\lambda=\{(t,a,b):Q(t,a,b)=D,\ a-b\equiv\lambda\pmod3\}.
\]
When $3\mid D$ there is just one root. Otherwise the two
parts are interchanged by negating $a,b$. Thus
$|S_\lambda|=\omega(D)r(D)$ with $\omega(D)=1$ or $1/2$,
respectively.

The target consists of proper classes of positive integral
binary quadratic forms $F=[A,B,C]$, written $Ax^2+Bxy+Cy^2$,
with $4AC-B^2=D$. We allow arbitrary content. Put
$w(F)=|\Aut^+(F)|$ for the order of the group of integral
automorphisms of determinant one. The Hurwitz number is
$H(D)=\sum_{[F]}2/w(F)$. The usual proper reduction convention
is $|B|\le A\le C$, with $B\ge0$ on either boundary.
The weights $2/w(F)$ are one except on multiples of
$[1,0,1]$ and $[1,1,1]$, where they are $1/2$ and $1/3$.
Indeed the proper symmetries are rotations of a plane
lattice. Besides the half-turn, the only possibilities by
integrality of the trace are rotations of order three, four
or six. A shortest vector and its quarter-turn or sixth-turn
then generate the lattice, since the square or triangular
lattice they span has covering radius smaller than that
shortest length.

\newpage
\begin{theorem}\label{main}
After fixing a primitive member of $S_\lambda$, there is
an explicit map from $S_\lambda$ to the proper classes above.
Each fibre is in bijection with the orbits of a free action
of $\Aut^+(F)$ on a set of twelve frames constructed from $F$.
In particular
\[
                 \omega(D)r(D)=6H(D).
\]
\end{theorem}

 \cite[II.10]{K} proves the identity by the trace formula
for optimal embeddings and asks in II.11(5) for a bijective
proof. Our proof is arithmetic. It uses the same quaternion
multiplication, written on two triangular grids, but computes
the maps in both directions by lattice operations. In
particular it does not infer a bijection from equality of two
counts. Dickson's theorem, also used in \cite[Lemma 10.2]{K},
supplies existence of a representation. We explain how to
make it primitive in Section~\ref{seed}.

The arithmetic classification complements extremal and spectrum questions for polyhexes. The sharp upper hull-area bound for edge-connected hexagonal cells is established in \cite{polyhexmax}; the spectrum result \cite{polyhexspectrum} uses the discriminant $h^2-12n+3$ of axial lattice hexagons to describe lower-area omissions. Here the focus is the explicit correspondence behind the enumeration of those lattice hexagons.

Here is the geometric convention. For $n$ lattice points
and half-perimeter $h$ of the polyhex take
$D=h^2-12n+3$ and $\lambda=-h\bmod 3$. The inverse of
The monograph's parameter substitution is
\[
 \sigma=(h-3-3t)/2,\quad z=(\sigma-a-2b)/3,\quad
 y=z+b,\quad x=y+a,\quad s=t+\sigma .
\]
The parity of $t$ and the choice of $\lambda$ give integral
coordinates. The side lengths of the lattice hexagon are
$x,y,z,t+x,t+y,t+z$ in the two corresponding triples.
Nonnegativity is automatic at the minimum lattice perimeter
in \cite[Lemma 10.5(i)]{K}. More generally, for any fixed
admissible $D$ one can choose $h$ sufficiently large with
$h^2\equiv D-3\bmod 12$ and $-h\equiv\lambda\bmod3$,
then $n=(h^2+3-D)/12$ and all lengths are nonnegative.
Thus the triples really do describe hexagons up to translation.
Quotienting by reflections and rotations would change the
question.

\section{Arithmetic on two triangular grids}
Write $e=(1+\sqrt{-3})/2$, $E=\Z[e]$, $\pi=2e-1$,
and $\OO=E+E i$ with $i^2=-1$ and $i z=\bar z i$ for $z\in E$.
Explicitly,
\[
 (z,w)(v,u)=(zv-w\bar u,zu+w\bar v),\quad
 (z,w)^*=(\bar z,-w),\quad N(z,w)=z\bar z+w\bar w .
\]
Multiplication is associative and the operations
satisfy $(xy)^*=y^*x^*$, $xx^*=N(x)$, and $N(xy)=N(x)N(y)$
by expansion. The trace is $\Tr x=x+x^*$. The units are
the twelve pairs of norm one. Every nonzero rational pair
has inverse $x^*/N(x)$.

Every nonzero right ideal (an additive subgroup closed under
right multiplication) is $g\OO$ for an element of least
positive norm. Indeed round the two coordinates of $g^{-1}x$
to nearest grid points. Each squared distance is at most
$1/3$ by the equilateral triangles of side one. Thus the
remainder $x-gk$ has norm at most $2N(g)/3$. For two
generators this division gives a terminating Euclidean
algorithm. Multiplication by $g$ scales lengths by
$\sqrt{N(g)}$ in dimension four, so
\begin{equation}\label{index}
                [\OO:g\OO]=N(g)^2 .
\end{equation}
All generators differ by right multiplication by a unit.

Let $\epsilon$ be zero for even $D$ and one otherwise. Encode
a triple by
\[
 T=(\epsilon+t\pi)/2+(a+be)i,\quad
 Y=2T-\epsilon,\qquad Y^2=-D .
\]
Equivalently $T$ has trace $\epsilon$ and norm
$(D+\epsilon^2)/4$. These conditions recover exactly the
triples, since in the basis $1,e,i,ei$ the last three
coordinates are $t,a,b$. We call $T$ primitive if their
gcd is one. Equivalently $T$ is nonscalar modulo every prime.
For primitive $T$,
\begin{equation}\label{central}
   \{x\in\OO:xT=Tx\}=\Z+\Z T .
\end{equation}
Indeed in the rational basis $\pi,i,\pi i$ the three
trace-zero basis elements anticommute in pairs, with their
pair products independent. A vanishing commutator forces the
two trace-zero parts to be proportional. Integrality of the
coefficient of $T$ follows from the gcd condition.

Reduction modulo $\pi\OO=\OO\pi$ gives $\F_3[i]=\F_9$,
since $e$ reduces to $-1$. The image of $T$ is
$\epsilon/2+\lambda i$. In particular conjugation by an
element of norm prime to three preserves this residue,
using division by its norm modulo three.

\subsection*{Matrices away from three}
For $m$ prime to three we use
\begin{equation}\label{matrix}
 \OO/m\OO\simeq M_2(\Z/m\Z),\qquad N=\det .
\end{equation}
Here are details including the prime two. Work first modulo
$p^j$. On the free module $E/p^j E$ let $z$ act by
multiplication and $i$ by $x\mapsto u\bar x$ where
$u\bar u=-1$. Modulo $p$ such a $u$ exists since the
quadratic algebra is a product of fields or the field
$\F_{p^2}$, with surjective norm in either case (use cyclicity
in the field). To lift from $p^l$ to $p^{l+1}$ multiply
by $1+p^l v$. Its norm is $1+p^l\Tr v$ modulo $p^{l+1}$,
and $\Tr e=1$. An operator $x\mapsto zx+wu\bar x$
determines $z,w$ by its values at $1,e$, since
$e-\bar e=\pi$ is invertible. This proves the isomorphism.
The determinant in that basis is $z\bar z+w\bar w$ by
expansion. Combine the factors by the Chinese remainder theorem.

\section{Obtaining a primitive reference triple}\label{seed}
Dickson \cite[Theorem IV]{D} gives $D=u^2+3v^2+3w^2$
because $D$ is not of the form $9^j(3m+2)$. Modulo four,
one of $v,w$ has the parity of $u$. Call it $v$, and take
$(t,a,b)=(w,(u-v)/2,v)$. This produces a triple without
using a class number identity.

Divide out its common factor to obtain a primitive triple
for a smaller discriminant. It suffices to lift any primitive
triple for $d$ to one for $p^2 d$, where $p\ne3$ is prime,
since the common factor is prime to three. Use $T$ for the
element of discriminant $-d$ in this step. The nonscalar
matrix of $T$ modulo $p$ has a line $L$ that it does not
preserve. The preimage of the matrices with columns in $L$
is a right ideal of index $p^2$. By \eqref{index} it is
$g\OO$ with $N(g)=p$. The image of $g$ modulo $p$ is
exactly $L$ and the kernel of $g^*$ is $L$, since
$g^*g=p$ and both have rank one. Hence $g^*Tg$ modulo $p$
is nonzero of rank one, thus nonscalar. Modulo any other
prime it is nonscalar by invertible conjugation and scaling.
Its trace is $p\Tr T$ and its discriminant
$(\Tr x)^2-4N(x)$ is $-p^2 d$. Subtract an integer to
normalize the trace to zero or one. This preserves all
nonscalarity conditions. At the end negate $a,b$ if needed
to obtain the prescribed residue. This proves existence.
One can simply use the first primitive solution in a finite
search, as in the accompanying program.

\section{From a triple to a form}
Fix this primitive $T$. For any triple of $S_\lambda$ let
$U$ be its element. Consider the lattice
\[
             \HH_U=\{q\in\OO: Uq=qT\}.
\]
The input $U$ need not be primitive. Put $X=2U-\epsilon$.

\begin{lemma}\label{q}
There exists $q\in\HH_U$ with coprime four coordinates and
$3\nmid N(q)$.
\end{lemma}
\begin{proof}
Any $Xv+vY$ intertwines since $X^2=Y^2=-D$.
If $3\nmid D$, take $v=1$, as $X$ and $Y$ have the same
nonzero image modulo $\pi$.

If $3\mid D$, write $X=x\pi$, $Y=\pi y$ with integral
$x,y$. Their norms are $D/3$, prime to three. For
$v=\pi^{-1}u$ the sum becomes
$x u+(\pi^{-1}u\pi)y$. Conjugation by $\pi$ negates the
$i$ component and induces $u\mapsto u^3$ in $\F_9$.
The two choices $u=1,i$ cannot both give zero modulo
$\pi$, since that would force $x+y=x-y=0$ there.
A nonzero residue is equivalent to norm prime to three.
In either case divide out the gcd of the four coordinates.
\end{proof}

Take such a $q$ and put $A=N(q)$. There is a unique
$s\bmod A$ for which
\begin{equation}\label{s}
                   qT\equiv s q\pmod {A\OO}.
\end{equation}
For $A=1$ this is vacuous. For each exact prime power
$p^j\mid A$, the matrix of $q$ has a unit entry and zero
determinant over $\Z/p^j\Z$. By invertible row and column
operations it becomes $\operatorname{diag}(1,0)$. Its image
is therefore free of rank one. The equality $Uq=qT$
makes that image invariant under $U$, which acts there by
a scalar. Combine the scalars. Uniqueness also follows by
applying a Bezout combination of the coordinates of $q$.

Choose a lift $s$ and set
\[
 z=T-s,\qquad r=qz/A,\qquad
 B=\epsilon-2s,\qquad C=N(r).
\]
Thus $q^*r=z$ and $N(z)=AC$. In particular
\begin{equation}\label{form}
 N(xq+yr)=Ax^2+Bxy+Cy^2,\qquad 4AC-B^2=D.
\end{equation}
The pair $q,r$ is a basis of $\HH_U$. Both members
intertwine, and for every $h\in\HH_U$ the product $q^*h$
commutes with $T$. By \eqref{central} write $q^*h=m+nz$
with integers $m,n$. Then $h=(m/A)q+nr$ and primitivity
of the coordinates of $q$ gives $A\mid m$.

Orient the lattice by requiring the coefficient of $T$ in
$q^*r$ to be positive. For a basis change this coefficient
is multiplied by its determinant, since $r^*q=B-z$.
Thus every positive basis has coefficient one, and
\eqref{form} gives a well-defined proper class independently
of all choices after fixing $T$.

\section{From a form to twelve frames}
Choose a representative $F=[A,B,C]$ with $3\nmid A$.
This is always possible. The three values at $(1,0)$,
$(0,1)$ and $(1,1)$ cannot all vanish modulo three, since
then $9\mid D$. Complete the first suitable vector to a
positive integral basis. Define
\[
 s=(\epsilon-B)/2,\qquad z=T-s,\qquad
                 J=A\OO+z\OO .
\]
Parity makes $s$ integral and $N(z)=AC$.

\begin{lemma}
The right ideal $J$ has index $A^2$.
\end{lemma}
\begin{proof}
Modulo each prime power exactly dividing $A$, the matrix of
$z$ has determinant zero and has a unit entry because $T$ is
primitive. As before it is equivalent to
$\operatorname{diag}(1,0)$. Thus the image of left
multiplication by $z$ on matrices modulo $p^j$ has
$p^{2j}$ elements. Consequently $J/A\OO$ has size $A^2$
inside a group of size $A^4$.
\end{proof}

For each generator $g$ of $J$ take
\begin{equation}\label{reverse}
       q=g^*,\qquad r=g^{-1}z,\qquad U=s+r q^* .
\end{equation}
All entries are integral, $N(q)=A$, $N(r)=C$ and
$q^*r=z$. In particular $Uq=qT$ and $Ur=rT$.
Conjugation by $q$ preserves trace and norm, and it
preserves the prescribed residue since $3\nmid A$.
Thus $U$ gives a member of $S_\lambda$. The four
coordinates of $q$ are coprime, as a common prime would
divide all coordinates of $z=q^*r$, contrary to primitivity
of $T$. The basis argument of the preceding section
therefore applies. This is a positive basis of $\HH_U$
giving precisely $F$.

Conversely suppose a positive basis $q,r$ of $\HH_U$
has form $F$. The coefficient of $T$ in $q^*r$ is one,
and its trace is $B$, so $q^*r=z$. Since also $q^*q=A$,
\[
                  J\subset q^*\OO .
\]
Both indices are $A^2$. Hence $q^*$ generates $J$, and
\eqref{reverse} recovers the given basis and triple.

\begin{proof}[Proof of Theorem~\ref{main}]
The twelve generators of $J$ give distinct ordered
frames. Two frames give the same
triple precisely when they differ by a positive basis
change preserving $F$. Indeed each is a positive basis of
$\HH_U$ if their triples agree.
Conversely a change of basis preserves the intertwining
equations, and any nonzero first vector determines $U$ by
conjugation. These basis changes act freely on frames.
Every triple mapping to the proper class of $F$ admits a
positive basis with that representative, so no triples are
omitted. The fibre has $12/w(F)$ elements. Summing over the classes
gives the desired formula for the cardinality of $S_\lambda$.
\end{proof}

This also specifies the markings without referring to the
input triples. For each reduced form make the leading
coefficient choice above by a fixed rule. Form the twelve
pairs \eqref{reverse} from the Euclidean algorithm and
units. Take the least pair in each orbit in lexicographic
order of its eight integer coordinates. The output of the
forward algorithm is the reduced form marked by the
representative of its basis orbit. To find that orbit, carry
the two basis vectors along in proper reduction and the
leading coefficient choice. The inverse reads $U$ directly
from the marked pair. This description applies unchanged
when a nontrivial common divisor occurs in $A,B,C$.

\section{Examples and checks}
At $D=31$ take $\lambda=1$ and the reference triple
$(3,-1,1)$. The three reduced forms are
$[1,1,8]$, $[2,-1,4]$ and $[2,1,4]$. The first has
$J=\OO$, so its six triples are precisely the distinct
unit conjugates of $T$. For the other two, the right
ideals are $2\OO+(T-1)\OO$ and $2\OO+T\OO$. They
give six triples each, accounting for half of $r(31)=36$.

For instance take $[2,1,4]$. In the coordinate order
$1,e,i,ei$ we have $T=(-1,3,-1,1)$ and $s=0$.
One can take
\[
  g=(0,-1,1,0),\quad q=(-1,1,-1,0),\quad r=(-1,-1,-1,1).
\]
Indeed $gr=T$, $gq=2$, and $N(g)=2$. Hence
$U=rg=(0,1,-1,-2)$, giving $(t,a,b)=(1,-1,-2)$.
The six markings are obtained by simultaneous left
multiplication of $q,r$ by the units modulo overall sign.

At $D=76$, with $\lambda=1$, take $(4,-3,2)$. The four
reduced forms are $[1,0,19]$, $[4,\pm2,5]$ and $[2,2,10]$.
The last has content two and gives six triples just as
the first three do. For the exceptional weights take
$D=3$ and $4$. In the former case the two triples are
$(\pm1,0,0)$, and in the latter the six solutions of
$a^2+ab+b^2=1$ split into two sets of three. These sizes
agree with the six and four proper symmetries of the
corresponding lattices.

The program \texttt{anc/verify.py} (run with argument \texttt{10000}) constructs the twelve frames
for each reduced form and computes the forward form afresh
from every resulting triple. It also enumerates the triples
independently and compares the sets, testing multiplicities
before taking the union. For $D\le10000$ with the stated
congruences it checks $2779$ discriminants, $73367$ forms
and $439948$ selected triples. These checks illustrate the
maps and are not needed for the proof.

The file \texttt{Item13Frames.lean} verifies the
multiplication and norm identities, the discriminant
calculation, the quadratic form on a frame, arithmetic
of the reverse map and inequalities used for division.
The integral lattice and orbit arguments are given by hand.
The proof uses a primitive reference triple and gives no
canonical identification independent of that choice.

\section*{Research provenance}
Generative AI substantially assisted mathematical exploration, manuscript preparation, exact computation and supporting Lean formalizations under Pragyaan Gaur's direction. The arithmetic identities and frame calculations have supporting Lean proofs; the integral lattice and orbit arguments are written proofs. Independent mathematical review is pending. The source collection is available at \url{https://github.com/pragyaangaur/discrete-geometry} and its archived snapshot at \href{https://doi.org/10.5281/zenodo.25339315}{10.5281/zenodo.25339315}.

\end{document}